\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.03in]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Free quotients of maximal rank for polynomial automorphism groups},
 pdfauthor={Sayed Barez},pdfsubject={Automorphisms of affine space and groups acting on trees},
 pdfkeywords={polynomial automorphisms, free quotients, affine Cremona group, group actions on trees, tame generators}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ini}{\operatorname{in}}
\newcommand{\xx}{\boldsymbol{x}}
\newcommand{\ee}{\boldsymbol{e}}
\newcommand{\zz}{\boldsymbol{\xi}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\FF}{\mathbb F}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\one}{\mathbf 1}
\newcommand{\m}{\mathfrak m}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\LARGE Free quotients of maximal rank for\\[3pt]polynomial automorphism groups}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let \(k\) be a field and \(n\ge3\). We construct a split epimorphism from the polynomial
automorphism group of affine \(n\)-space onto a free group of rank \(\max\{\aleph_0,|k|\}\). The
restriction to the subgroup of Jacobian determinant one is still split surjective. For any
prescribed degree bound, the kernel can contain all automorphisms of degree at most that bound,
every element of every algebraic subgroup, all tame automorphisms and all extensions by the
identity from fewer variables. We give explicit polynomial lifts of a free basis. The proof counts
changes of a degree filtration, proves their finiteness using deformations of a plane through a
generic point, and uses the almost stability theorem to obtain the free quotient. We also determine
the possible nonabelian free quotient ranks over commutative rings.
\end{abstract}

\section{Introduction}

Let \(k\) be a field. Write
\[
 G=\Aut_k k[t_1,\ldots,t_n],\qquad
 G_1=\ker(\Jac:G\longrightarrow k^\times),\qquad
 \kappa=\max\{\aleph_0,|k|\}.
\]
Here \(\Jac\) denotes the Jacobian determinant. The chain rule implies
that it is a nonzero constant for each automorphism. We use abstract
groups and polynomial identities over \(k\), including when \(k\) is
finite. Inverse pullback identifies \(G\) with the group of polynomial
automorphisms of \(\A_k^n\). Write \(\FF(I)\) for the abstract free
group with basis \((a_f)_{f\in I}\), and \(\FF_\kappa\) for its
isomorphism type when \(|I|=\kappa\).

\begin{mainthm}\label{thm:main}
For each \(n\ge3\) and integer \(D\ge1\), there is a split epimorphism
\[
                  \pi:G\longrightarrow\FF_\kappa
\]
with a section taking values in \(G_1\). Its kernel contains the normal
closure \(N_D\) of the union of these three sets.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item All elements \(g\) such that \(\sup_{j\in\Z}\deg(g^j)<\infty\),
including every element of every algebraic subgroup.
\item All automorphisms of degree at most \(D\).
\item All tame automorphisms and all extensions by the identity from
fewer variables.
\end{enumerate}
For each prescribed finite jet order at the origin, all basis lifts
can be chosen to agree with the identity to that order.
\end{mainthm}

The degree of an automorphism is the largest total degree of its
coordinates. The tame subgroup is generated by affine maps and
elementary shears, each of which adds to one variable a polynomial in
the others. An \emph{extension by the identity} acts on a proper subset
of the variables by an automorphism over \(k\) and fixes the remaining
variables. In particular its changed entries are independent of the
added variables.

The rank is maximal by cardinality. In particular, every group
generated by at most \(\kappa\) elements is a quotient of both \(G/N_D\)
and \(G_1/(G_1\cap N_D)\). Even over a finite field this includes every
countable group. The choice of quotient depends on \(D\). For \(n\le2\),
every homomorphism to a free group has cyclic image, as shown in
Section~\ref{sec:threshold}.

\begin{mainthm}\label{thm:letters}
For \(n\ge3\) and \(D\ge1\) there is an explicit family
\((S_f)_{f\in I}\) in \(G_1\), with
\(|I|=\kappa\), such that the images of the \(S_f\) freely generate a
free factor of \(G/N_D\). The epimorphism of Theorem~\ref{thm:main}
can be chosen to send each \(S_f\) to \(a_f\) and to induce the
explicit homomorphism
\(\chi:G\to\Z^{(I)}\) of Section~\ref{sec:cocycle}
on abelianizing the target.
\end{mainthm}

\subsection{Comparison with earlier results}

For certain rational affine surfaces, Blanc and Dubouloz
\cite[Theorem~1]{BD} found an uncountably generated free subgroup
in the quotient by the subgroup generated by algebraic subgroups.
In birational geometry, Blanc,
Lamy and Zimmermann \cite[discussion following Theorem~C]{BLZ} asked
about normal generation of the affine three-space automorphism group
by tame maps and a single further element. Blanc, Schneider and Yasinsky
\cite[Theorem~A]{BSY} constructed a free quotient of continuum rank for
the complex Cremona group in dimension at least four. Our generators
admit a three-shear factorization over a rational function field.
Consequently every homomorphism from the ambient birational group to
a free group kills them, as we show in Proposition~\ref{prop:bir}.

Blanc \cite[pp.~2--3]{Blanc} discusses the abstract simplicity question
for the Jacobian-one group in dimension at least three over infinite
fields. Zygad{\l}o \cite{Zygadlo} studied the normal subgroup generated
by automorphisms with bounded degree growth, and Lewis \cite{Lewis}
studied normal generation relative to the normal closure of the
special linear group. Theorem~\ref{thm:main} yields proper nontrivial abstract
normal subgroups and excludes several proposed generating sets.
The distinction between abstract and algebraic quotients is visible
on polynomial families in Section~\ref{sec:family}.

\subsection{Proof strategy}

An irrational weight distinguishes two kinds of coordinate tuples.
For a fixed automorphism \(F\) we consider all translates of the
filtrations in Section~\ref{sec:weights}. Only finitely many change
their marking under \(F\), by Theorem~\ref{thm:finite}. The proof replaces an unbounded change of
coordinates by a plane of bounded degree passing through a single
generic point. Every formal arc in the bounded family through such a plane
is induced by a triangular affine reparametrization.

Section~\ref{sec:comparison} distinguishes the orbits attached to
different labels. Section~\ref{sec:directed} proves that each \(S_f\)
changes the marking at precisely one filtration and only in one direction. Summing the signed changes gives an integer index
for each \(f\). Keeping their locations gives a cocycle in a direct
sum of regular modules. The almost stability theorem of Dicks and
Dunwoody \cite{DD,Dicks} produces a tree. A second cocycle identifies
the subgroup generated by the distinguished elements as a vertex
group with trivial incident edge groups. Corollary~\ref{cor:normal}
in Section~\ref{sec:consequences} applies the result to normal generation. Proposition~\ref{prop:jump} and
Theorem~\ref{thm:family} describe two ways polynomial families
interact with the quotient.

\section{Polynomial lifts of the generators}\label{sec:lifts}

Put \(s=n-2\), \(R=k[\xx,y,z]\), \(\xx=(x_1,\ldots,x_s)\) and
\(K=k(\xx)\). We compose ring automorphisms by
\((gF)(a)=g(F(a))\). If \(P\) is the coordinate tuple of \(g\),
then \(F(P)\) is the tuple of \(gF\).

Let \(\Lambda\) consist of the coordinate forms \(x_i\) and the
pairwise sums \(x_i+x_j\) for \(i<j\). Fix an integer \(M\ge1\) and set
\begin{equation}\label{eq:base}
         h=\left(\prod_{L\in\Lambda}L(L-1)\right)^M,\qquad B=h^2 .
\end{equation}
All the factors \(L,L-1\) are pairwise nonassociate irreducibles,
also in characteristic two. Define the label set \(I\) by
\begin{equation}\label{eq:labels}
 \begin{aligned}
 f(y)&=y^r+y^{r-2}+y^{r-3}+a y^{r-4},\qquad a\in k,\\
 r&>\max\{6,\deg B,D^{n-1}\},\qquad r\cdot1_k\ne0 .
 \end{aligned}
\end{equation}
There are infinitely many eligible integers \(r\) in every
characteristic. Thus \(|I|=\kappa\). For \(f\in I\) put
\[
 U_f=Bz-f(y),\qquad f^+(y)=f(y)+h f'(y)f(y).
\]
Define \(S_f\) to fix \(\xx\) and send \(y,z\) to
\begin{equation}\label{eq:change}
                    Y=y+hU_f,\qquad Z=\frac{U_f+f^+(Y)}B .
\end{equation}

\begin{lemma}\label{lem:lifts}
The substitutions \eqref{eq:change} are polynomial automorphisms of
Jacobian determinant one. Their inverse formulas are polynomial over
the same ground field.
\end{lemma}
\begin{proof}
Modulo \(h^2\), the numerator for \(Z\) is
\[
 U_f+f(y)+h f'(y)\big(U_f+f(y)\big)\equiv0.
\]
For the inverse put \(U=BZ-f^+(Y)\), \(y=Y-hU\), and
\(z=(U+f(y))/B\). The last numerator is congruent to
\(-h f'(Y)(f(Y)+U)\) modulo \(h^2\), and \(f(Y)+U\) is divisible by
\(h\). Over \(K\) these formulas are inverse by substitution.
The successive changes
\[
 (y,z)\longmapsto(y,U_f)\longmapsto(Y,U_f)\longmapsto(Y,Z)
\]
have relative determinants \(B,1,B^{-1}\), respectively.
Their product is the full determinant since the base is fixed.
\end{proof}

\begin{example}
For \(n=3,\ D=M=1\) over \(\C\), take
\(h=x(x-1)\) and \(f=y^7+y^5+y^4\). Over a field of characteristic
seven one may use \(r=8\) instead. The correction \(h f'f\)
ensures polynomiality while introducing a term of degree \(2r-1\)
in \(y\) whose coefficient survives modulo \(h^2\).
\end{example}

\begin{prop}\label{prop:bir}
Every homomorphism from \(\Aut_k\Frac R\) to a free group kills every
\(S_f\). In particular the epimorphism of Theorem~\ref{thm:letters}
does not extend to the Cremona group.
\end{prop}
\begin{proof}
In \(K[y,z]\) let \(E_c\) add \(c(y)\) to \(z\), and let \(L_b\) add
\(bz\) to \(y\), where \(b\in K\). With the ring composition convention,
\[
                 S_f=E_{-f/B}\,L_{hB}\,E_{f^+/B}.
\]
Each factor belongs to an additive one-parameter subgroup, obtained by
multiplying its increment by a scalar. Such a subgroup is torsion in
positive characteristic and divisible in characteristic zero. Its
image in a free group is trivial, since a free group is torsion-free
and the cyclically reduced length of a nonidentity element bounds the
orders of its roots.
\end{proof}

\section{Weighted degrees and changes of marking}\label{sec:weights}

Fix an irrational real number \(1<\theta<2\). For each \(f\) of
degree \(r\) in \eqref{eq:labels}, assign weights
\(0,1,r,\theta\) to \(\xx,y,z,U_f\), respectively. Define \(\mu_f\)
of a nonzero element of \(R\) to be the largest weight in its unique
expression of \(y\)-degree less than \(r\) in these generators.
Indeed, division by \(f(y)+U_f-Bz\), monic in \(y\), gives this
normal form and never increases weight. Set \(\mu_f(0)=-\infty\).

Equivalently, on \(K[y,U_f]\) we use monomial weights \(1,\theta\).
Substitution of \(z=(U_f+f(y))/B\) gives the leading monomial
\(B^{-j}y^{i+rj}U_f^b\) for \(y^iz^j U_f^b\), \(0\le i<r\).
The two exponents determine \(i,j,b\), and distinct exponent pairs
give distinct weights. Thus the degree is additive on products and
the associated graded ring is
\begin{equation}\label{eq:graded}
  \gr_{\mu_f} R=k[\xx,y,z,W]/(Bz-y^r),\qquad W=\ini U_f .
\end{equation}
Here \(\ini\) denotes the highest weight class. The displayed ring
embeds in \(K[y,W]\) by \(z=y^r/B\), as follows from the same normal
monomials. Each nonzero initial form has the shape
\(A(\xx)y^iz^j W^b\) with \(0\le i<r\).
Call a tuple of polynomial coordinates \emph{marked for \(f\)} if
some entry has irrational weight, equivalently \(b>0\).

\subsection{Additive actions}

An additive action is a \(k\)-algebra map
\(\alpha_t:R\to R[t]\) with \(\alpha_0=\id\) and
\(\alpha_u\alpha_t=\alpha_{u+t}\) in independent parameters.
The \emph{order} of a nonzero element is the degree in \(t\) of its
image. Orders add on products in a domain, and order zero is
equivalent to invariance. Using all coefficients of the action works
over finite fields as well.

\begin{lemma}\label{lem:actions}
Every nontrivial additive action on \(R\) induces a nontrivial additive
action on \eqref{eq:graded}. The order of the initial form of an
element is at most its original order. Every additive action on the
graded ring fixes the base variables \(x_i\).
\end{lemma}
\begin{proof}
For \(\alpha_t=\sum D_j t^j\) take the maximum
\[
 c=\max_{\substack{a\in\{x_1,\ldots,x_s,y,z,U_f\}\\ j>0,\ D_j a\ne0}}
             \frac{\mu_f(D_j a)-\mu_f(a)}{j}.
\]
The set is finite and nonempty. The product rule on normal expressions
bounds the shift of \(D_j\) by \(jc\) on all of \(R\). On the
weight-\(l\) piece use its induced map to weight \(l+jc\), assigning
zero to absent graded pieces. A strict drop in degree persists under
further bounded shifts. Thus both the product rule and the identities
\(D_iD_j=\binom{i+j}{i}D_{i+j}\) pass to the graded ring. Attainment
of the maximum gives nontriviality, and passing to initial forms can
only lower the order.

For the last assertion extend scalars to an algebraic closure.
The graded presentation remains a domain. The singular locus has
irreducible components
\[
                   V(y,L-a),\qquad L\in\Lambda,\quad a=0,1.
\]
Indeed the derivative with respect to \(z\) is \(B\), the equation gives
\(y=0\) when \(B=0\), and all first derivatives of \(B\) vanish on
its zero set by \eqref{eq:base}. Each listed component is preserved
by an additive action, since the acting group is connected. In
particular \(V(x_i)\), which set-theoretically equals \(V(y,x_i)\)
here, is preserved. On any orbit starting outside it the value of
\(x_i\) is a polynomial without a zero. It is therefore constant.
Density gives the required polynomial identity, which descends to \(k\).
\end{proof}

\begin{lemma}\label{lem:mark}
In a marked tuple each entry of irrational weight has initial form
\(A(\xx)W^b\) with \(b>0\), and every other entry lies in \(k[\xx]\).
At least two entries have irrational weight.
\end{lemma}
\begin{proof}
Translate one coordinate of the tuple while fixing a specified
marked entry and any one other entry. This is possible because \(n\ge3\).
By Lemma~\ref{lem:actions} the induced action on the graded ring is
nontrivial and fixes both initial forms. Since one contains \(W\),
additivity of order forces \(W\) to be fixed. The action must then
move \(y\) and \(z\), with
\(\operatorname{ord}(z)=r\operatorname{ord}(y)\) by \(Bz=y^r\).
Thus neither invariant initial form can involve \(y\) or \(z\).
Weight zero forces the element itself to be in \(k[\xx]\).
At most \(s=n-2\) entries can belong to that subring by algebraic
independence.
\end{proof}

\subsection{Degree bounds}

\begin{prop}\label{prop:bounds}
Suppose \(P\) is marked for \(f\) and \(F(P)\) is unmarked. Some entry
of \(F(P)\) specializes outside \(k[y]\) at \(\xx=0\). If its weight
is \(p\), then
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 r\le p&\le\deg F,\qquad \mu_f(F_l(P))\le\deg F,\\
 \mu_f(P_l)&\in\{b\theta:0\le b\le\deg F^{-1},\ b\in\Z\}
               \qquad(1\le l\le n).
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
The specializations generate \(k[y,z]\). A normal monomial of weight
less than \(r\) has no \(z\)-factor and specializes into \(k[y]\)
because \(U_f\) specializes to \(-f(y)\). This proves the lower bound.
In particular the initial form of the specified unmarked entry
contains a positive power of \(z\).

Translate a coordinate of \(P\) while fixing a marked entry.
The graded action fixes \(W\) and moves \(y,z\) as above.
On the initial form \(A(\xx)y^i z^j\) of any entry of \(F(P)\)
its order is at least \(i+rj\), the weight of the entry. The original
order is at most \(\deg F\), by expressing the entry in the coordinates
of \(P\).

Conversely, translate a coordinate of \(F(P)\) while fixing the
specified entry of weight \(p\). Its initial form forces \(z\), and
therefore \(y\), to be fixed. The graded action must move \(W\).
The order of \(A(\xx)W^b\) is then at least \(b\), whereas the order
of the corresponding entry of \(P\) is at most \(\deg F^{-1}\).
Lemma~\ref{lem:mark} proves the remaining assertion.
\end{proof}

\begin{cor}\label{cor:unchanged}
Tame automorphisms, automorphisms of degree at most \(D\), and
extensions by the identity from fewer variables preserve the marking
of every tuple.
\end{cor}
\begin{proof}
An elementary change leaves at least one irrational entry of a
marked tuple untouched. This applies in both directions, and affine
changes reduce to one-entry changes and permutations by elimination.
For the degree bound use \eqref{eq:bounds} in both directions and
\(\deg(F^{-1})\le(\deg F)^{n-1}\). To see the latter inequality over
an algebraic closure, pull back a general affine line under \(F\).
It is cut out by \(n-1\) equations of degrees at most \(\deg F\).
Intersecting with a general affine hyperplane gives
\(\deg F^{-1}\) points counted with multiplicity, by the inverse
polynomial parametrization of the line. B\'ezout gives the bound.

For an extension from fewer variables, every component \(F_l\) omits
at least one variable. If \(P\) were marked and \(F(P)\) unmarked,
choose the entry of weight \(p\) in Proposition~\ref{prop:bounds}.
Translate a coordinate of \(P\) omitted in this entry. This fixes the
entry, so its initial form forces \(y,z\) to be fixed. But the
translation leaves at least one marked coordinate of \(P\) untouched,
forcing \(W\) to be fixed as well. This contradicts nontriviality of
the induced action. The argument also applies to \(F^{-1}\).
\end{proof}

\section{The orbits of the filtrations}\label{sec:comparison}

Let \(\Omega\) consist of the degree functions
\(\omega=\mu_f\circ g\) on \(R\), for \(g\in G,\ f\in I\). It is a
right \(G\)-set under composition. Define \(m(\omega)\) to be one if
some standard variable has irrational \(\omega\)-degree and zero
otherwise. Thus \(m(\mu_f)=0\), and \(m(\mu_f\circ g)\) is the marking
of the coordinate tuple of \(g\) for \(f\).

\begin{lemma}\label{lem:compare}
Suppose \(f,g\in I\), \(A\) is a polynomial automorphism in the base
variables, and \((P,Q)\) is a pair of plane coordinates over \(k[\xx]\).
Choose \(u=g\) or \(u=g^+\), evaluating its base coefficients at \(A\).
If
\begin{equation}\label{eq:comparison}
 P\in K+Ky,\qquad V=B(A)Q-u(A,P)\in K+Ky+KU_f ,
\end{equation}
then \(u=g=f\). The substitution \((A,P,Q)\) is tame and preserves
\(\mu_f\).
\end{lemma}
\begin{proof}
We have $P=dy+b(\xx)$ with $d\in k^*$ by polynomial invertibility, since the relative Jacobian is a
unit. In fact $Q=e z+q(\xx,y)$ with $e\in k^*$, because completing the coordinate $P$ gives an
automorphism in the one remaining variable. Write $V=c U_f+j y+l$ over $K$. The coefficient $c$ is
nonzero. Comparing the $y^r$ coefficient in the original variables, $r=\deg f$, shows $c\in
k[\xx]$, then $j,l\in k[\xx]$ as well.

Now $e B(A)=c B$. The factors of $B$ and of $B(A)$ have the same number of distinct prime factors
and the same multiplicities. Thus $c$ is a unit, $h(A)$ is proportional to $h$ and $A$ is affine,
since each $A_i$ itself is a prime factor of $B(A)$ up to a unit. Reduction modulo $B$ gives
\[
                  u(A,dy+b)\equiv c f(y)-j y-l\pmod{B}.
\]
Reducing first modulo $x_1$ shows the two degrees $\deg f,\deg g$ coincide. If $u=g^+$, the
coefficient of $y^{2r-1}$ on the left is $r d^{2r-1}h(A)$, nonzero modulo $h^2$. This excludes that
case.

For $u=g$, comparing degrees $r,r-1,r-2,r-3$ in order gives
\[
               c=d^r,\quad b\equiv0\pmod B,\quad d^2=d^3=1.
\]
Thus $d=1$, and comparison in degree $r-4\ge2$ identifies the parameter. The stated triangular
changes on $y,U_f$ preserve the weights in both directions, and $(A,P,Q)$ is tame by its displayed
shape.
\end{proof}

\begin{cor}\label{cor:orbits}
The orbits \(\Omega_f=\mu_f G\), \(f\in I\), are pairwise disjoint.
Each \(\mu_f\) has tame stabilizer.
\end{cor}
\begin{proof}
If \(\mu_f\circ T=\mu_g\), the degree-zero subalgebra \(k[\xx]\)
forces \(T\) to restrict to an automorphism \(A\) of the base. Write
\(P=T(y)\) and \(Q=T(z)\). The weights \(1,\theta\) of \(T(y),T(U_g)\)
and \(1<\theta<2\) give precisely \eqref{eq:comparison}.
Apply Lemma~\ref{lem:compare}.
\end{proof}

\section{Finiteness of the changes}\label{sec:finite}

\begin{thm}\label{thm:finite}
For each \(F\in G\), the set
\[
           \{\omega\in\Omega:m(\omega F)\ne m(\omega)\}
\]
is finite. Its cardinality is bounded in terms of \(n,\deg F,\deg F^{-1}\).
\end{thm}
\begin{proof}
By replacing \(F\) by \(F^{-1}\) and \(\omega\) by \(\omega F\)
we can treat just the passage from a marked tuple \(P\) to an unmarked
tuple \(F(P)\). Write
\[
       d_l=\mu_f(P_l),\qquad e_l=\mu_f(F_l(P)).
\]
By \eqref{eq:bounds} the first list uses integer multiples of
\(\theta\) up to \(\theta\deg F^{-1}\) and the second list uses integers
up to \(\deg F\). There are therefore finitely many lists across all labels. Fix one list. The degrees of the polynomial coordinates
in \(P\) may be arbitrarily large.

\smallskip\noindent
\emph{A plane through one generic point.}
Choose once and for all an independent generic point $\mathbf a=(a_1,\ldots,a_n)$ and let $\mathcal
K$ be an algebraic closure of $k(\mathbf a)$. On $\mathcal K[v,w]$ take monomial degree $\nu$ with
weights $1,\theta$. Form the affine algebraic set of polynomial $n$-tuples $Q(v,w)$ and points
$b\in\mathcal K^2$ satisfying
\begin{equation}\label{eq:incidence}
          \nu(Q_l)\le d_l,\qquad \nu(F_l(Q))\le e_l,\qquad Q(b)=\mathbf a .
\end{equation}
For each \(l\) use as parameters the coefficients of just the
monomials of weight at most \(d_l\) in \(Q_l\). The second bounds
amount to setting higher-weight coefficients equal to zero in a
polynomial of bounded ordinary degree. Thus this incidence set depends
only on \(F\) and the lists, with no bound required on \(P^{-1}\).
Consider the triangular affine group
\[
        \psi(v,w)=(cv+d,ew+iv+j),\quad ce\ne0,
\]
acting by $(Q,b)\mapsto(Q\circ\psi,\psi^{-1} b)$. It preserves $\nu$.

Each transition supplies a point of \eqref{eq:incidence}. Write $(\zz,\eta,\zeta)$ for the inverse
of the coordinate parametrization $P$ evaluated at $\mathbf a$. Put
\[
 Q_0=P\left(\zz,v,\frac{w+f(v)}{B(\zz)}\right),\qquad
 b_0=(\eta,B(\zz)\zeta-f(\eta)).
\]
The $\xi_i$ are algebraically independent over $k$ by invertibility.
In particular \(B(\zz)\ne0\), and substituting \(\xx=\zz\) into any
nonzero leading coefficient over \(K\) preserves its nonvanishing. Hence for every $a\in R$,
\[
                     \nu(a(Q_0))=\mu_f(a(P)).
\]
In particular the orbit of this point determines the entire degree function in
\(\Omega\), including its label by Corollary~\ref{cor:orbits}.

\smallskip\noindent
\emph{Formal deformations.}
Consider a formal arc $(Q_t,b_t)$ of \eqref{eq:incidence} through this point over $\mathcal
K[[t]]$. Apply the original inverse of $P$ to $Q_t$, giving polynomials $X_i,Y,Z$ in $v,w$ over
this power series ring. Put $V=B(X)Z-f(Y)$. The substitution $\Phi$ sending $\xx,y,z,U_f$ to
$X,Y,Z,V$ has respective constant terms in $t$
\[
            \zz,\qquad v,\qquad (w+f(v))/B(\zz),\qquad w .
\]
Suppose a coefficient of positive $t$-order increases the weight of any generator. Then there is an
attained positive maximum
\[
      q=\max_{a,\ j>0}\frac{\nu([t^j]\Phi(a))-\mu_f(a)}{j},
\]
where $a$ ranges over those $s+3$ generators. Indeed the numerator is bounded above by the finite
monomial support in $v,w$. Give $t$ weight $-q$. A series of bounded support in \(v,w\) then has
only finitely many
terms above any fixed weight. Its maximal weight part is a polynomial
in \(v,w,t\), and these parts multiply. Write $X',Y',Z',W'$ for the top parts of the substitutions.
They have the original weights by the constant terms and satisfy
\begin{equation}\label{eq:motion}
                       B(X')Z'=(Y')^r .
\end{equation}

For every polynomial $a\in R$, the part of $\Phi(a)$ at weight $\mu_f(a)$ is obtained by evaluating
its symbol on these top parts, by normal forms.

On the other hand, $\Phi(P_l)=Q_{t,l}$ and $\Phi(F_l(P))=F_l(Q_t)$, so by \eqref{eq:incidence}
their top parts contain no $t$, since $q>0$. Choosing a marked entry and an entry of weight $p\ge
r$ in the unmarked tuple gives
\[
   A(X')(W')^b=A(\zz)w^b,\qquad
   C(X')(Y')^i(Z')^j=C(\zz)v^{i+rj}/B(\zz)^j ,
\]
with $b,j>0$ and nonzero right sides. View both identities as polynomial identities in \(t\) over
\(\mathcal K(v,w)\). The right sides have degree zero, hence every
nonzero factor on the left has degree zero. Since \(b,j>0\), we obtain
\(W'=w\) and \(Z'=v^r/B(\zz)\).

\smallskip\noindent
\emph{Rigidity of the base.}
Work over an algebraic closure of $\mathcal K(v,w)$. If the tuple \(X'\) is nonconstant in \(t\),
write $X'_i=R_i(t^a)$ for the largest common power $a$ of the positive characteristic permitting
this, or $a=1$ in characteristic zero. By \eqref{eq:motion} every root multiplicity of
$B(R_1,\ldots,R_s)$ is divisible by $r$, since $a$ is prime to $r$. Indeed \(B(X')\) is a nonzero
constant times an \(r\)th power
by \eqref{eq:motion}. Substituting \(t^a\) multiplies each root
multiplicity by \(a\) in the purely inseparable case.
Its value at zero is \(B(\zz)\ne0\).
At least one \(R_i\) has nonzero derivative, by maximality of \(a\)
in positive characteristic. Put $m_0=\max_i\deg R_i>0$. Some $L\in\Lambda$ makes $P_0=L(R)$ of
degree $m_0$ with nonzero derivative. Indeed if every coordinate of maximal degree has zero
derivative, add one of lower degree having nonzero derivative.

The disjoint root sets of $P_0,P_0-1$ contain at least $m_0+1$ points together. Their total
multiplicity is $2m_0$ and the excess above simple multiplicity is bounded by $\deg P_0'\le m_0-1$.
Each is a root of \(B(R_1,\ldots,R_s)\) of multiplicity at least \(r\).
This yields the incompatible inequalities
\[
 r(m_0+1)\ \le\ \deg B(R_1,\ldots,R_s)
          \ \le\ m_0\deg B\ <\ r m_0 .
\]

Thus \(X'=\zz\) and \((Y')^r=v^r\) by \eqref{eq:motion}.
It follows that \(Y'\) is constant in \(t\) and equals its value \(v\) at zero. None of the top parts depends on $t$,
contradicting attainment of the positive maximum.

Consequently $X$ has weight zero, $Y$ weight at most one and $V$ weight at most $\theta$ in $v,w$,
coefficient by coefficient. Because $Q_t(b_t)=\mathbf a$, we have $X=\zz$. Since \(1<\theta<2\),
the pair $(Y,V)$ is a triangular affine transformation $\psi_t$ reducing to the identity, hence
invertible over the series ring. The formula for $Z$ now gives $Q_t=Q_0\circ\psi_t$ and
$b_t=\psi_t^{-1} b_0$.

\smallskip\noindent
\emph{Counting components.}
Call a point \emph{actual} if it arises from a transition as above.
Every irreducible component of \eqref{eq:incidence} through an actual point $(Q_0,b_0)$ lies in its orbit
closure. Otherwise choose an irreducible curve through the point whose generic point avoids the
closure. To see existence, use a finite Noether normalization of that component and a line through
the image point not contained in the image of the proper closed subset. Each component of its
inverse image through the point has dimension at least one by the height theorem and at most one by
finiteness, hence dominates the line. Normalizing the curve and completing at a point above ours
gives a formal arc whose generic point avoids the orbit closure,
contradicting the preceding factorization through the orbit.

The orbit closure is irreducible since the triangular affine group is. It therefore equals the
component, and its constructible orbit contains a dense open by Chevalley's theorem \cite{Stacks}.
If two actual points belong to one component, their two dense open
subsets intersect. They therefore belong to the same orbit and give
the same degree function. Finally \eqref{eq:incidence} has a bounded number of variables and
equations of bounded degrees in terms of $n,\deg F,\deg F^{-1}$, by \eqref{eq:bounds}. Its
component count is uniformly bounded by the affine B\'ezout inequality (intersect with one equation
at a time, retaining components contained in it). Summing over the lists and the two orientations
proves the theorem.
\end{proof}

\section{One change in a prescribed direction}\label{sec:directed}

\begin{prop}\label{prop:one}
For every \(g\in I\) and every \(\omega\in\Omega\),
\begin{equation}\label{eq:one}
 m(\omega S_g)-m(\omega)=\one_{\{\mu_g\}}(\omega).
\end{equation}
\end{prop}
\begin{proof}
Work with a transition for $\mu_f$ in either direction. Write the unmarked tuple as $(A,P,Q)$ and
the marked one as $(A,P',Q')$. The \(s\) common entries have integral weight because they belong
to the unmarked tuple. They therefore lie in \(k[\xx]\) by Lemma~\ref{lem:mark}. They give an
automorphism of the base. Indeed $k(\xx)$ is algebraic over $k(A)$ by transcendence degree, and an
element of $k[A,P,Q]$ algebraic over $k(A)$ belongs to $k[A]$ by polynomial independence. Thus
$P,Q$ are coordinates over $k[\xx]$.

Orient the change from the unmarked tuple to the marked one.
If this uses \(S_g\), put \(u=g\). If it uses \(S_g^{-1}\), put
\(u=g^+\). Then
\[
          V=B(A)Q-u(A,P),\qquad P'=P\pm h(A)V .
\]
Both \(P'\) and \(Q'\) have irrational weight by Lemma~\ref{lem:mark}. In the plane $K[y,U_f]$ both
$(P,V)$ and $(P',V)$ are coordinate pairs.

We use the following fact about these pairs. If one member has irrational weight and the other
integral weight, the leading monomials are algebraically independent. The integral one is a
nonconstant power of $y$ up to scale and the irrational one involves $U_f$. Independence implies
that their leading monomials generate
\(K[y,U_f]\). Indeed, express \(y\) and \(U_f\) as polynomials in
the pair. Each polynomial's highest weighted part evaluates
nontrivially on the two initial monomials by independence. Thus up to scale the leading monomials
are $y,U_f$ themselves. By $1<\theta<2$ the integral member belongs to $K+Ky$ and the other to
$K+Ky+KU_f$ with nonzero $U_f$ coefficient.

If $V$ had integral weight, apply this to $(P',V)$. The nonzero $U_f$ coefficient of $P'$ would
persist in $P=P'\mp h(A)V$, contrary to $P$ having integral weight. So $V$ has irrational weight.
Apply the fact to $(P,V)$ to obtain exactly \eqref{eq:comparison}. Lemma~\ref{lem:compare} rules
out the inverse, forces $f=g$ and identifies the initial unmarked degree function with $\mu_g$. Conversely
the standard tuple goes from unmarked to marked by the \(h U_g\) term of \eqref{eq:change}, since
\(\theta>1\).
This proves \eqref{eq:one}.
\end{proof}

The sign in \eqref{eq:one} comes from the term \(h g'g\). It is
detectable modulo \(h^2\) in the comparison lemma, even though
the numerator defining the new \(z\)-coordinate is divisible by
\(h^2\).

\section{A cocycle with values in regular modules}\label{sec:cocycle}

Write \(\Z[\Omega]\) for the finitely supported integer functions on
\(\Omega\), identifying \([\omega]\) with the indicator of a point.
Give this group the left action \(F\cdot[\omega]=[\omega F^{-1}]\).
Theorem~\ref{thm:finite} allows us to define
\[
 c(F)(\omega)=m(\omega F)-m(\omega),\qquad
 c(FH)=c(F)+F\cdot c(H).
\]
For each label, sum over its orbit to obtain
\begin{equation}\label{eq:chi}
 \chi:G\longrightarrow\Z^{(I)},\qquad
 \chi(F)_f=\sum_{\omega\in\Omega_f} c(F)(\omega).
\end{equation}
The orbit sums are invariant under translation. Hence \(\chi\)
is a homomorphism. Equation~\eqref{eq:one} gives
\(\chi(S_f)=\ee_f\), the corresponding basis vector.

Let \(Q=G/N_D\), write \(\bar a\) for the image of \(a\in G\), and
set \(s_f=\overline{S_f}\). Push the cocycle through the module map
\begin{equation}\label{eq:push}
 \Z[\Omega]\longrightarrow \Z[Q]^{(I)},\qquad
 [\mu_f\circ a]\longmapsto\bar a^{-1}\ee_f .
\end{equation}
Here \(\ee_f\) has the group-ring identity in its \(f\)-slot.
Corollary~\ref{cor:orbits} and the inclusion of the tame group in
\(N_D\) give well-definedness. Indeed \(\mu_f\circ a=\mu_f\circ a'\)
implies \(a(a')^{-1}\) is in the stabilizer. The inverse on the
right of \eqref{eq:push} makes this a map of left \(G\)-modules.
Call the pushed cocycle \(\widetilde d\).

\begin{prop}\label{prop:descend}
The cocycle \(\widetilde d\) descends to a cocycle
\begin{equation}\label{eq:regular}
 d:Q\longrightarrow\Z[Q]^{(I)},\qquad
 d(uv)=d(u)+u d(v),\qquad d(s_f)=\ee_f .
\end{equation}
Its coordinatewise augmentation pulls back to \(\chi\).
\end{prop}
\begin{proof}
On tame automorphisms, those of degree at most \(D\), and extensions
by the identity, \(c\) vanishes by Corollary~\ref{cor:unchanged}.
Suppose \(u\) has bounded degrees of its powers. Theorem~\ref{thm:finite}
bounds \(\|c(u^j)\|_1\) uniformly in \(j\), since both \(u^j\) and
\(u^{-j}\) have bounded degree. The map \eqref{eq:push} does not
increase this norm. As \(\bar u=1\), we have
\[
       j\|\widetilde d(u)\|_1=\|\widetilde d(u^j)\|_1=O(1)
       \qquad (j\ge1).
\]
Thus \(\widetilde d(u)=0\). Every algebraic subgroup has a uniform
degree bound, by expanding the coordinate functions of its action
on a finite affine cover of the parameter group.

Each of these generators acts trivially on the module. For such
a generator \(u\) and any \(a\in G\) the cocycle identity gives
\(\widetilde d(aua^{-1})=\bar a\widetilde d(u)=0\).
It follows that \(\widetilde d\) vanishes on \(N_D\) and descends
as claimed. The basis identity follows from \eqref{eq:one}, and
the augmentation assertion follows from \eqref{eq:push}.
\end{proof}

\section{From the cocycle to a split free quotient}\label{sec:tree}

In this section all groups and sets may have arbitrary cardinality.
We write \(\epsilon:\Z[P]\to\Z\) for augmentation, which adds the
coefficients. We use the same notation for its direct sums.

\begin{lemma}\label{lem:tree}
Let \(P\) be a group, \(J\) a set, and
\(b:P\to\Z[P]^{(J)}\) a left cocycle. There is a \(P\)-tree with a vertex
whose stabilizer is \(\ker b\), and with finite edge stabilizers.
On every original vertex stabilizer, \(b\) is a coboundary with a
finitely supported primitive.
\end{lemma}
\begin{proof}
Identify \(\Z[P]^{(J)}\) with the finitely supported functions
on \(E=P\times J\). The group acts freely on \(E\) by left translation
in the first coordinate. Set
\[
 \ell(t,j)=b(t^{-1})(1,j).
\]
The identity \(b(t^{-1}u)=b(t^{-1})+t^{-1}b(u)\), evaluated at
\((1,j)\), gives
\[
        \ell(u^{-1}t,j)-\ell(t,j)=b(u)(t,j).
\]
Hence the set of functions \(E\to\Z\) that differ from \(\ell\) on a
finite set is \(P\)-invariant. The almost stability theorem
\cite[Theorem~1.2]{Dicks} makes this almost equality class the vertex
set of a \(P\)-tree. Its hypotheses hold since \(E\) is free and the
value set has trivial action. The stabilizer of \(\ell\) is \(\ker b\).
An edge stabilizer preserves the finite nonempty difference set of
its endpoints and is finite, since any point in this set has trivial
stabilizer in \(P\).

If \(u\) fixes the vertex \(\ell+c\), with \(c\) finitely supported,
then \(b(u)=c-uc\). Subdivision removes any inversions, introducing
only finite vertex stabilizers.
\end{proof}

\begin{lemma}\label{lem:factor}
Suppose a group \(P\) admits a cocycle \(d:P\to\Z[P]^{(I)}\)
and elements \(s_f\) with \(d(s_f)=\ee_f\) for every \(f\).
Then \(S=\langle s_f:f\in I\rangle\) is a free factor of \(P\),
freely generated by the indicated elements.
\end{lemma}
\begin{proof}
Take a shortest nonempty reduced word in these letters representing
the identity, if one exists. Its successive prefixes are distinct in
\(P\) except for the final return to the identity. The word is
cyclically reduced by minimality. By the cocycle rule a step
\(u\to us_f\) contributes \(u\ee_f\), and its reverse contributes
\(-u\ee_f\). Opposite contributions could cancel only if the same
labelled edge were traversed in opposite directions. On this path
that would require adjacent inverse letters, including across the end
of the word. Thus the cocycle has nonzero value on the identity,
a contradiction.

To detect the whole subgroup as a vertex group, form a second cocycle
\begin{equation}\label{eq:second}
      b(u)=u-1-\sum_{f\in I}d_f(u)(s_f-1)\in\Z[P].
\end{equation}
The sum is finite, and right multiplication commutes with the left
regular action. This cocycle vanishes on each \(s_f\).
The map \(\Z[P]\to\Z[P/S]\) sends \(b(u)\) to \([uS]-[S]\).
Consequently \(\ker b=S\).

By Lemma~\ref{lem:tree}, \(S\) is a vertex stabilizer in a tree
with finite edge stabilizers. Subdivide if needed. All edge groups
incident to this vertex are trivial because \(S\) is torsion-free.
In the Bass--Serre presentation \cite[Chapter~I, Section~5]{Serre},
choose a maximal subtree in the quotient graph and use this vertex
as a lift. No edge relation identifies a nontrivial element of \(S\).
The presentation therefore splits as a free product with factor \(S\).
This includes the case \(P=S\).
\end{proof}

\begin{prop}\label{prop:preserve}
Under the hypotheses of Lemma~\ref{lem:factor}, there is an
epimorphism \(\pi_P:P\to\FF(I)\) sending \(s_f\) to \(a_f\)
whose abelianization is \(\epsilon d\). It kills \(\ker d\).
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:tree} to \(d\) itself. Let \(p:P\to L\)
be the quotient by the normal closure of the vertex stabilizers
after subdivision. By the graph-of-groups presentation, \(L\) is the
free fundamental group of the quotient graph. In particular \(p\)
kills \(\ker d\).

Push \(d\) into \(\Z[L]^{(I)}\) by applying \(p\) to group-ring
coefficients. On each original vertex stabilizer the pushed
coboundary vanishes, since the stabilizer acts trivially on this
module. On each new finite stabilizer the pushed cocycle is a
homomorphism to a torsion-free additive group, hence zero.
As in Proposition~\ref{prop:descend}, it descends to a cocycle
\(d_L\) on \(L\), with \(d_L(p(s_f))=\ee_f\) and
\(\epsilon d_L\circ p=\epsilon d\).

Lemma~\ref{lem:factor}, now using \eqref{eq:second} inside \(L\),
makes the subgroup on the \(p(s_f)\) a free factor. Its complementary
factor is free by Nielsen--Schreier. Send each \(p(s_f)\) to \(a_f\).
For each basis element \(x\) of the complementary factor choose a
word in the \(a_f\) with exponent vector \(\epsilon d_L(x)\).
Such a word exists by finite support. The resulting homomorphism on
\(L\), composed with \(p\), has all the asserted properties.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:letters}]
Apply Lemma~\ref{lem:factor} and Proposition~\ref{prop:preserve}
to \(Q\) and \eqref{eq:regular}. The composite
\(G\to Q\to\FF(I)\) sends \(S_f\) to \(a_f\), with augmentation
\eqref{eq:chi}. Sending the free letters back to the \(S_f\) gives
a section in \(G_1\) by Lemma~\ref{lem:lifts}.

For a prescribed jet order \(l\), choose \(M>l\) in \eqref{eq:base}.
Write \(\m=(\xx,y,z)\). Then \(h,U_f\in\m^M\), because
\(r-4\ge M\) by \eqref{eq:labels}. Clearly \(Y-y\in\m^M\).
Taylor expansion in \eqref{eq:change} gives
\[
 Z-z\equiv f^{[2]}(y)U_f^2+(f'f)'(y)U_f\pmod h ,
\]
where \(f^{[2]}(y)\) is the coefficient of \(t^2\) in \(f(y+t)\).
Indeed the terms of first order in \(h\) in the numerator sum to
\(h f'(y)(U_f+f(y))=h^3 f'(y)z\). Thus \(Z-z\in\m^M\).
This argument uses no division by factorials in the ground field.
\end{proof}

\section{Consequences for generation and normal subgroups}\label{sec:consequences}

\begin{cor}\label{cor:normal}
The groups \(G\) and \(G_1\) each have exactly \(2^\kappa\) normal
subgroups. Each abelianization has \(\Z^{(I)}\) as a direct summand.
For any \(E\subset G\) of cardinality less than \(\kappa\),
\[
         G/\langle\!\langle N_D,E\rangle\!\rangle
         \twoheadrightarrow \FF_\kappa,
\]
where the denominator is the normal closure of \(N_D\cup E\) in \(G\).
\end{cor}
\begin{proof}
The section splits the abelianized epimorphism. Take inverse images of
the subgroups spanned by arbitrary subsets of the abelian basis and use
the cardinality bound \(|G|=\kappa\). For the last claim, the words
\(\pi(e)\), \(e\in E\), involve fewer than \(\kappa\) basis letters
in total, since each support is finite. Kill just those letters. The
remaining basis still has cardinality \(\kappa\).
\end{proof}

Thus even one arbitrary additional element together with all tame
automorphisms fails to normally generate \(G\). This answers the
question in
\cite[discussion following Theorem~C]{BLZ}. The same conclusion inside
\(G_1\) holds starting with \(G_1\cap N_D\). The abstract simplicity
question discussed in \cite[pp.~2--3]{Blanc} thus has a negative answer
for \(n\ge3\). The subgroup \(G_1\cap N_D\) is nontrivial since it
contains translations. The homomorphism \(\chi\) is already surjective on \(G_1\), so
the Jacobian alone cannot describe the abelianization of \(G\).

\subsection{Additive and algebraic subgroups}

Let \(U\) be the subgroup generated by the \(k\)-valued time maps
of all polynomial additive actions. These maps have determinant
one, since an action has polynomial inverse at the negative parameter,
and the determinant specializes to one at zero. Also \(U\) is normal
by conjugation. For each action the degrees of its time maps are
uniformly bounded, and the powers of any one time map are again time
maps. Therefore
\[
                 U\subsetneq G_1,\qquad
                 G_1/U\twoheadrightarrow\FF_\kappa .
\]
This answers the equality question in \cite[p.~1]{Zaidenberg}, where
\(U\) and \(G_1\) are denoted by \(\mathrm{SAut}\) and
\(\mathrm{JAut}\), respectively. Even the subgroup generated by all
algebraic subgroups of \(G_1\) lies in the kernel.

\subsection{Four generation conjectures}

Theorem~\ref{thm:main} gives negative answers to Conjectures 1, 2,
3 and 5 in the preprint numbering of Maubach and Poloni
\cite[Sections~4.2--4.3]{MP}, in dimension \(n\ge3\) over the
respective ground fields.
\begin{description}
\item[Conjecture 1.] In characteristic zero the exponential of a locally nilpotent
derivation is a time map of an additive action. Linear maps have
iterates of degree one.
\item[Conjecture 2.] For a locally finite derivation over \(\C\), every coordinate
belongs to a finite-dimensional stable space. On that space every
integer power of its exponential is a matrix exponential, so all
degrees remain bounded.
\item[Conjecture 3.] Over any field a uniform degree bound for the positive iterates
also bounds the degrees of the negative iterates by the inverse degree
estimate in Corollary~\ref{cor:unchanged}.
\item[Conjecture 5.] Every conjugate of a linear automorphism has bounded degrees of
iterates. This treats the stated range
\(\operatorname{char} k\ne2\). The obstruction also holds in
characteristic two.
\end{description}
Conjecture 4 in \cite{MP} allows generators that fix a coordinate
and use it in the other images. Indeed every \(S_f\) fixes the base
variables and uses them as coefficients. Thus the families used to detect failure of the other four generation
statements already belong to the proposed generating subgroup in
Conjecture 4. Its status remains separate.

\subsection{Stable tameness}

Each \(S_f\) is a two-variable automorphism over the regular ring
\(k[\xx]\). It is stably tame over that ring by
\cite[Theorem~4.10]{BEW}. Relative elementary maps are elementary
in all variables. After stabilization the invertible linear matrices
over \(k[\xx]\) are products of elementary matrices and constant
diagonal matrices by Suslin's theorem \cite[Theorem~3.23]{BEW}.
Hence the stably tame subgroup of \(G_1\) itself surjects onto
\(\FF_\kappa\). In the original dimension, no \(S_f\) is a product
of conjugates of tame automorphisms, since \(\pi(S_f)=a_f\).
Adjoining a fixed coordinate puts it in the kernel of the quotient
constructed in the next dimension.

\section{Polynomial families and arbitrary assignments}\label{sec:family}

\subsection{A fixed quotient on constructible sets}

\begin{prop}\label{prop:jump}
For the quotient in Theorem~\ref{thm:letters} and every label \(f\)
there is a polynomial automorphism \(S_f(t)\) over \(k[t]\) of
Jacobian one, with \(S_f(0)=\id,\ S_f(1)=S_f\), satisfying
\begin{equation}\label{eq:jump}
 \pi(S_f(c))=
 \begin{cases}
  1 & c=0,\\
  a_f & c\in k^\times .
 \end{cases}
\end{equation}
If \(k\) is algebraically closed, every function on the \(k\)-points
of an affine variety with finitely many values in \(\FF(I)\) and
constructible fibers can be written as a polynomial family of Jacobian-one
automorphisms followed by this same \(\pi\).
\end{prop}
\begin{proof}
In \eqref{eq:change} use
\[
       Y=y+t hU_f,\qquad
       Z=\frac{U_f+f(Y)+t h f'(Y)f(Y)}{B}.
\]
The divisibility argument in Lemma~\ref{lem:lifts} works over \(k[t]\).
At \(c\ne0\) the change from \(P\) to \(P'\) in the proof of
Proposition~\ref{prop:one} has multiplier \(c h(A)\).
The coefficient excluding the reverse direction is now a nonzero
scalar multiple of \(c h(A)\) modulo \(B\). Thus
\(d(\overline{S_f(c)})=\ee_f\).
The cocycle rule shows that \(s_f^{-1}\overline{S_f(c)}\in\ker d\).
Proposition~\ref{prop:preserve} kills this kernel, proving \eqref{eq:jump}.

Substitute a regular function on the parameter variety for \(t\).
This realizes a given letter on a principal open and the identity on
its complement. The indicator of a constructible set is an integral
linear combination of indicators of principal opens by
inclusion--exclusion, because finite intersections are principal
and opens are quasi-compact. For a single letter, take the corresponding
integer powers and multiply. For a word, perform this construction
one letter at a time in order. Finally multiply across the disjoint
fibers. At any parameter at most one of the prescribed words is active.
\end{proof}

Over an infinite field, \eqref{eq:jump} gives a direct test of the
kernel along a polynomial curve. The family
\(c\mapsto S_f^{-1}S_f(c)\) takes values in the kernel for every \(c\ne0\),
and its value at \(0\) maps to \(a_f^{-1}\). The inverse image of the kernel on this curve is
therefore the punctured affine line, a dense proper open set.

\subsection{A family with independently prescribed images}

\begin{mainthm}\label{thm:family}
Fix \(k,n,D\) as in Theorem~\ref{thm:main}. There is a polynomial
family \(a\mapsto S_a\) over \(k\), with polynomial inverse in the
same parameter and Jacobian determinant one, with the following
property. For every abstract group \(P\) and every function
\(u:k\to P\) there is a homomorphism \(\varphi:G\to P\) satisfying
\[
 \varphi(S_a)=u(a)\quad(a\in k),\qquad
 N_D\subseteq\ker\varphi,\qquad \varphi(G)=\langle u(k)\rangle.
\]
The same holds simultaneously for a countable list of affine parameter
varieties and arbitrary functions on their \(k\)-points. The family
degree may depend on the variety.
\end{mainthm}
\begin{proof}
For one parameter use \eqref{eq:labels} at a single eligible exponent
\(r\) and vary \(a\). By Theorem~\ref{thm:letters} the corresponding
automorphisms map to distinct members of the free basis. Send these
letters to the assigned values and all other letters to the identity.

For the list, embed each variety into some \(\A^m\), with \(m\)
depending on the variety. Choose a different eligible \(r>m+5\) for
each one and replace the last term of \(f\) in \eqref{eq:labels} by
\[
                      \sum_{j=1}^m a_j y^{r-3-j}.
\]
In Lemma~\ref{lem:compare} the four highest prescribed coefficients
still force \(d=1\) and \(b\equiv0\bmod B\). Each remaining specified
exponent is at least two, so comparing coefficients identifies the
entire tuple. All other arguments use only monicity, the degree
conditions and coefficients in \(k\). The finite incidence sets
in Section~\ref{sec:finite} remain independent of the label.
Use the construction with this label set and apply the universal
property of the free group.
\end{proof}

\section{The possible ranks over commutative rings}\label{sec:ring}

\begin{mainthm}\label{thm:ring}
Let \(A\) be a commutative ring with identity and \(n\ge3\).
For either the group of polynomial \(A\)-algebra automorphisms or its
Jacobian-one subgroup, a nonabelian free group of rank \(\rho\)
is a quotient if and only if some prime ideal \(\mathfrak p\) satisfies
\[
                   \rho\le\max\{\aleph_0,|A/\mathfrak p|\}.
\]
In particular both groups over \(\Z\) have countably infinite rank
free quotients.
\end{mainthm}
\begin{proof}
For sufficiency take \(k=\Frac(A/\mathfrak p)\). Reduce coefficients
modulo \(\mathfrak p\) and extend to \(k\). After applying the free
quotient over \(k\), retain only the letters indexed by coefficients
\(a\in A/\mathfrak p\) in \eqref{eq:labels}. Their number is
\(\max\{\aleph_0,|A/\mathfrak p|\}\), since infinitely many \(r\)
are available. Each such letter admits a lift over \(A\) by choosing
any representative of \(a\). Indeed, for each fixed \(r\), the formulas
in Lemma~\ref{lem:lifts} and their inverse and determinant identities
hold over \(\Z[a]\) by polynomial division and cancellation there.
They specialize to arbitrary rings, including those with nilpotents.
Projection to any smaller set of letters proves sufficiency.

For necessity, write \(\Gamma\) for the chosen group and \(K_J\)
for the kernel of reduction modulo an ideal \(J\). Then
\begin{equation}\label{eq:commutator}
                     [K_J,K_L]\subseteq K_{JL}.
\end{equation}
Indeed a substitution congruent to the identity modulo \(J\) changes
any polynomial with coefficients in \(L\) by a polynomial with
coefficients in \(JL\). Apply this to each increment in the two
orders of composition.

Fix a surjection onto the nonabelian free group. For every $g$ of nontrivial image, let $C(g)$ be
the ideal generated by the coefficients of the differences from the identity on the $n$
coordinates. The image of $K_{C(g)}$ is nontrivial and normal. Two nontrivial normal subgroups of a
nonabelian free group cannot commute, since the centralizer of a nonidentity element is cyclic and
no nontrivial cyclic subgroup is normal. Both facts follow from the translation axis in the free
Cayley tree.

By \eqref{eq:commutator}, iterated commutators show that every finite product of the ideals $C(g)$
is nonzero. Take an ideal $\mathfrak p$ maximal among ideals containing none of these products,
including the empty product $A$. It exists by Zorn's lemma because the products are finitely
generated. If $a,b\notin\mathfrak p$, each enlarged ideal $\mathfrak p+(a)$ and $\mathfrak p+(b)$
contains such a product, so $ab\notin\mathfrak p$ by multiplying them. Thus $\mathfrak p$ is prime.
Every element of $K_{\mathfrak p}$ maps trivially by construction. The image of \(\Gamma\) after
reduction has cardinality at most
\(\max\{\aleph_0,|A/\mathfrak p|\}\) by counting polynomials.
The free quotient factors through this image, proving the bound.
\end{proof}

\section{The dimension threshold}\label{sec:threshold}

\begin{prop}\label{prop:low}
For \(n=1,2\) over a field \(k\), every homomorphism from
\(\Aut_k(\A^n)\) to a free group factors through the Jacobian
determinant and has cyclic image. Its Jacobian-one subgroup has
no nontrivial homomorphism to a free group.
\end{prop}
\begin{proof}
In dimension two the Jung--van der Kulk theorem
\cite[Theorem~1.2]{Lamy} gives generation by affine maps and
elementary shears. Translations and elementary linear transvections
are themselves shears. The determinant-one subgroup is generated by
shears, since diagonal matrices normalize them and all resulting
diagonal factors of total determinant one are products of elementary
matrices. Each shear belongs to an additive one-parameter subgroup.
The argument of Proposition~\ref{prop:bir} kills all these subgroups
under any homomorphism to a free group. The remaining image is
abelian and therefore cyclic. In one variable the same conclusion
follows from the affine formula and the translation subgroup.
\end{proof}

Combining Proposition~\ref{prop:low} with Theorem~\ref{thm:main}
gives the exact threshold for arbitrary ground fields. In dimensions
at least three, Section~\ref{sec:lifts} supplies the lifts,
Section~\ref{sec:tree} makes them a free basis in the image, and
Theorem~\ref{thm:ring} in Section~\ref{sec:ring} gives the exact
restriction imposed by a general coefficient ring.

\end{document}